\documentclass[
  aps,
  pra,
  reprint,
  superscriptaddress,
  amsfonts,amssymb,amsmath
]{revtex4-2}

\usepackage{newtxtext}
\usepackage{amsthm} 
\usepackage{newtxmath}
\usepackage{xcolor}
\usepackage{physics}
\usepackage{hyperref}
\hypersetup{
  setpagesize  = false,
  colorlinks   = true,
  urlcolor     = blue,
  linkcolor    = blue,
  citecolor    = blue
}

\theoremstyle{plain}
\newtheorem{theorem}{Theorem}
\newtheorem{lemma}{Lemma}
\newtheorem{corollary}{Corollary}
\theoremstyle{remark}

\newcommand{\CZ}{\mathrm{CZ}}

\begin{document}

\title{Stabilizer R\'enyi entropies are magic monotones only at integer orders}
\author{Masahiro Hoshino}
\email{hoshino-masahiro921@g.ecc.u-tokyo.ac.jp}
\affiliation{Department of Physics, The University of Tokyo, 7-3-1 Hongo, Bunkyo-ku, Tokyo 113-0033, Japan}

\begin{abstract}
  A magic monotone must not increase when stabilizer operations convert one
  state into another. For pure states, the stabilizer R\'enyi entropies are
  known to satisfy this condition at every integer order $\alpha\ge2$ and to
  violate it for $\alpha<2$. We prove that they also violate it at every
  noninteger order $\alpha>2$. The integers $\alpha\ge2$ are therefore the
  only orders $\alpha>0$ at which the stabilizer R\'enyi entropies are magic
  monotones for pure states. For every other order, we construct explicit pure
  states whose entropy increases with certainty under a single Pauli measurement
  followed by a Clifford correction that depends on the outcome. For
  $\alpha=1$ and for every noninteger $\alpha>1$, the increase can grow
  linearly with the number of qubits.
\end{abstract}

\maketitle

Stabilizer R\'enyi entropies quantify nonstabilizerness, or magic, in terms of
the moments of Pauli expectation values~\cite{Leone2022}. To qualify as magic
monotones, they must not increase when stabilizer operations convert one pure
state into another. Whether this is the case depends on the R\'enyi order
$\alpha$. Haug and Piroli found counterexamples for $\alpha<2$ and showed
that, at every order, the entropies can increase on average over measurement
outcomes~\cite{Haug2023}. Leone and Bittel then proved that the entropies are
monotones for pure states at every integer order
$\alpha\ge2$~\cite{Leone2024}. Their theorem does not cover the noninteger
orders $\alpha>2$, although one might expect monotonicity to hold there as
well, since it holds at the neighboring integers. We prove that it fails at
every noninteger $\alpha>2$, so the integers $\alpha\ge2$ are the only
orders $\alpha>0$ at which the stabilizer R\'enyi entropies are magic
monotones for pure states.

\section{Definitions and main result}

For a pure $n$-qubit state $\ket{\psi}$ and an order $\alpha>0$, we
define the Pauli moment $P_\alpha$, which is called the stabilizer purity in
Ref.~\cite{Leone2024}, and for $\alpha\ne1$ the stabilizer R\'enyi entropy
$M_\alpha$ by
\begin{align}
  P_\alpha(\psi) & =2^{-n}\sum_{P\in\{I,X,Y,Z\}^{\otimes n}}
  |\langle\psi|P|\psi\rangle|^{2\alpha},
  \label{eq:moment-def}                                      \\
  M_\alpha(\psi) & =\frac{\log P_\alpha(\psi)}{1-\alpha},
  \label{eq:sre}
\end{align}
where $\log$ denotes the natural logarithm. Since $P_1(\psi)=1$ for every
pure state, the limit $\alpha\to1$ exists and defines
$M_1(\psi)=-\partial_\alpha P_\alpha(\psi)|_{\alpha=1}$.

A stabilizer protocol consists of Clifford unitaries, Pauli measurements, the
preparation of additional qubits in $\ket{0}$, and the discarding of qubits,
where each step may depend on earlier outcomes and on classical randomness. It
converts $\ket{\psi}$ into $\ket{\phi}$ deterministically if it ends in
$\ket{\phi}$ for all measurement outcomes. We call $M_\alpha$ a pure-state
magic monotone if
\begin{equation}
  M_\alpha(\phi)\le M_\alpha(\psi)
  \label{eq:monotone}
\end{equation}
whenever a stabilizer protocol converts a pure qubit state $\ket{\psi}$ into
a pure qubit state $\ket{\phi}$ deterministically.

\begin{theorem}
  \label{thm:counterexamples}
  Let $\alpha>0$ be a real number with $\alpha\notin\{2,3,\ldots\}$. Then
  there are explicit pure qubit states $\ket{\psi}$ and $\ket{\phi}$ such
  that $M_\alpha(\phi)>M_\alpha(\psi)$ and a stabilizer protocol with a single
  one-qubit Pauli measurement converts $\ket{\psi}$ into $\ket{\phi}$
  deterministically. If $\alpha\ge1$, there is a sequence of such pairs for
  which the number $n$ of qubits in $\ket{\psi}$ tends to infinity and
  $M_\alpha(\phi)-M_\alpha(\psi)=c_\alpha n+O(1)$ with a constant
  $c_\alpha>0$.
\end{theorem}

\begin{corollary}
  \label{cor:integer}
  For real $\alpha>0$, $M_\alpha$ is a pure-state magic monotone if and only
  if $\alpha$ is an integer and $\alpha\ge2$.
\end{corollary}

Monotonicity at the integers $\alpha\ge2$ was proved in
Ref.~\cite{Leone2024}, and Theorem~\ref{thm:counterexamples} rules out all other
orders.

\section{A seven-qubit example}
\label{sec:example}

We first discuss a small example that violates monotonicity for all
$2<\alpha<3$. Let $\ket{e_i}$ denote the six-qubit computational basis state
in which only the $i$th qubit is in $\ket{1}$. Consider the states
\begin{align}
  \ket{\psi} & =\frac{1}{\sqrt8}\biggl[\Bigl(\ket{000000}
                                  +\sum_{i=1}^{6}\ket{e_i}\Bigr)\ket{0}+\ket{111111}\ket{1}\biggr],
  \label{eq:seven-input}                                                                            \\
  \ket{\phi} & =\frac{1}{\sqrt8}\Bigl(\ket{000000}
  +\sum_{i=1}^{6}\ket{e_i}+\ket{111111}\Bigr).
  \label{eq:seven-output}
\end{align}

\emph{Protocol.} We measure $X$ on the last qubit of $\ket{\psi}$. Both
outcomes occur with probability $1/2$. The outcome $+1$ leaves the other six
qubits in the state $\ket{\phi}$. The outcome $-1$ leaves them in the same
state except that the term $\ket{111111}$ has the opposite sign. A $\CZ$
gate on the first two qubits corrects this sign, because $\ket{111111}$ is the
only one of the eight basis states in Eq.~\eqref{eq:seven-output} in which both
of these qubits are in $\ket{1}$.

\emph{Pauli moments.} Let $\langle P\rangle$ denote the expectation value of a
Pauli string $P$. We begin with $\ket{\phi}$. If $P$ consists of $k$
operators $Z$ and $6-k$ identities, then
$\langle P\rangle=[1+(6-2k)+(-1)^k]/8$. Thus $|\langle P\rangle|$ is $1$
for $k=0$, $1/2$ for the $28$ strings with $k=1,2,5,6$, and $0$ for
$k=3,4$. Every other string flips some of the qubits, so $\langle P\rangle$
can be nonzero only if $P$ maps one of the eight basis states in
Eq.~\eqref{eq:seven-output} to another. No two of the $28$ pairs of basis
states differ on the same set of qubits. Each string therefore connects at most
one pair, and each pair is connected by $2^6=64$ strings. The two resulting
terms of absolute value $1/8$ add up for half of these strings and cancel for
the other half. Hence $28\times32=896$ strings have
$|\langle P\rangle|=1/4$.

For $\ket{\psi}$, the strings with $I$ or $X$ on the last qubit give the
same nonzero values of $|\langle P\rangle|$, equally often. If the last
operator is $Z$ or $Y$, the term $\ket{111111}\ket{1}$ acquires an
additional minus sign. Among these strings, there are again $896$ that flip
some of the first six qubits and have $|\langle P\rangle|=1/4$. The strings
with $Z$ on the last qubit, and with $k$ operators $Z$ and $6-k$
identities on the others, have $\langle P\rangle=[1+(6-2k)-(-1)^k]/8$. Hence
$|\langle P\rangle|$ is $3/4$ for the $8$ strings with $k=0,1,6$ and
$1/4$ for the $56$ strings with $k=2,3,4,5$. All remaining strings have
$\langle P\rangle=0$. With $2\times896+56=1848$, we obtain
\begin{align}
  P_\alpha(\psi) & =\frac{1}{2^7}\left[1+8\left(\tfrac{9}{16}\right)^{\alpha}
                                   +\frac{28}{4^{\alpha}}+\frac{1848}{16^{\alpha}}\right], \\
  P_\alpha(\phi) & =\frac{1}{2^6}\left[1+\frac{28}{4^{\alpha}}
                                   +\frac{896}{16^{\alpha}}\right].
\end{align}

\emph{Violation of monotonicity.} The difference is
\begin{equation}
  P_\alpha(\psi)-P_\alpha(\phi)=\frac{1}{2^7}\left[
    8\left(\tfrac{9}{16}\right)^{\alpha}+\frac{56}{16^{\alpha}}
    -\frac{28}{4^{\alpha}}-1\right].
  \label{eq:seven-difference}
\end{equation}
The right-hand side vanishes for $\alpha=1$, $2$, and $3$. As a linear
combination of four exponential functions of $\alpha$, it has at most three
real zeros, counted with multiplicity (see Lemma~\ref{lem:exponential} below).
It therefore has no other zeros and changes sign at each of these three. Since
it tends to $-1/2^7$ as $\alpha\to\infty$, it is positive for
$2<\alpha<3$. Since $1-\alpha<0$, Eq.~\eqref{eq:sre} then gives
$M_\alpha(\phi)>M_\alpha(\psi)$, which violates Eq.~\eqref{eq:monotone}. At
$\alpha=5/2$, for example, the entropy increases by
$\frac23\log\frac{357}{352}\approx0.0094$.

\section{Proof of Theorem~\ref{thm:counterexamples}}
\label{sec:proof}

We generalize the example in two ways. Blocks of $2m$ qubits instead of six
give counterexamples for $m-1<\alpha<m$, and using $B$ blocks with a single
measured qubit makes the entropy increase grow with $B$.

\subsection{States and protocol}

Let $m\ge2$ and $B\ge1$ be integers. Let $e_1,\ldots,e_{2m}$ be the
standard basis vectors of $\mathbb F_2^{2m}$, let $\mathbf 1=(1,\ldots,1)$,
and let $S=\{0,e_1,\ldots,e_{2m},\mathbf 1\}$. We define
$f:S\to\mathbb F_2$ by $f(\mathbf 1)=1$ and $f(z)=0$ for all other
$z\in S$. Consider the states
\begin{align}
  \ket{\phi_m}
   & =\frac{1}{\sqrt{2m+2}}\sum_{z\in S}\ket{z},
  \label{eq:output}                                    \\
  \ket*{\psi_{m,B}}
   & =\frac{1}{(2m+2)^{B/2}}\sum_{z_1,\ldots,z_B\in S}
  \ket{z_1\cdots z_B}\notag                            \\[-2pt]
   & \hspace{6em}\otimes\ket{f(z_1)+\cdots+f(z_B)},
  \label{eq:input}
\end{align}
where the sum in the last ket is taken modulo two. The state
$\ket*{\psi_{m,B}}$ has $n=2mB+1$ qubits. The example of
Sec.~\ref{sec:example} corresponds to $m=3$ and $B=1$.

\begin{lemma}
  \label{lem:protocol}
  A stabilizer protocol with a single one-qubit Pauli measurement converts
  $\ket*{\psi_{m,B}}$ into $\ket{\phi_m}^{\otimes B}$ deterministically.
\end{lemma}

\begin{proof}
  As in Sec.~\ref{sec:example}, we measure $X$ on the last qubit. Both
  outcomes occur with probability $1/2$. The outcome $+1$ leaves the other
  qubits in the state $\ket{\phi_m}^{\otimes B}$. The outcome $-1$ leaves
  them in the same state except that the term $\ket{z_1\cdots z_B}$ is
  multiplied by $(-1)^{f(z_1)+\cdots+f(z_B)}$. A $\CZ$ gate on the first two
  qubits of each block removes these signs, because $\mathbf 1$ is the only
  element of $S$ whose first two entries are both one.
\end{proof}

\subsection{Pauli moments}

For $a,b\in\mathbb F_2^{2m}$, we define $X^a$ and $Z^b$ by
$X^a\ket{z}=\ket{z+a}$ and $Z^b\ket{z}=(-1)^{b\cdot z}\ket{z}$. Every Pauli
string on $2m$ qubits equals $X^aZ^b$ for a unique pair $(a,b)$, up to a
phase that does not affect $P_\alpha$. For $s\in\{0,1\}$, let
\begin{align}
  C_s(a,b)    & =\frac{1}{2m+2}
  \sum_{\substack{z\in S\\ z+a\in S}}(-1)^{b\cdot z+sf(z)},
  \label{eq:Cs}                  \\
  A_s(\alpha) & =\frac{1}{4^{m}}
  \sum_{a,b\in\mathbb F_2^{2m}}|C_s(a,b)|^{2\alpha}.
  \label{eq:As}
\end{align}
Here $C_0(a,b)=\langle\phi_m|X^aZ^b|\phi_m\rangle$, so
$A_0(\alpha)=P_\alpha(\phi_m)$.

\begin{lemma}
  \label{lem:shift}
  For every nonzero $a\in\mathbb F_2^{2m}$, there is at most one unordered
  pair $\{z,z'\}\subset S$ with $z+z'=a$. Consequently, for every
  $a\in\mathbb F_2^{2m}$, the sum $f(z)+f(z+a)$ takes the same value for all
  $z\in S$ with $z+a\in S$.
\end{lemma}

\begin{proof}
  The sum of two distinct elements of $S$ is equal to $e_i$, $e_i+e_j$
  with $i<j$, $\mathbf 1+e_i$, or $\mathbf 1$. These vectors have Hamming
  weights $1$, $2$, $2m-1$, and $2m$, which are all different because
  $m\ge2$, and different pairs of the same type have different sums. This
  proves the first claim. The second follows because $f(z)+f(z+a)$ does not
  change when $z$ and $z+a$ are exchanged, and because it is always zero for
  $a=0$.
\end{proof}

\begin{lemma}
  \label{lem:moments}
  For every $\alpha>0$, we have $P_\alpha(\phi_m^{\otimes B})=A_0(\alpha)^B$
  and
  \begin{equation}
    P_\alpha(\psi_{m,B})=\frac{A_0(\alpha)^B+A_1(\alpha)^B}{2}.
    \label{eq:moment}
  \end{equation}
\end{lemma}

\begin{proof}
  The first identity holds because $P_\alpha$ is multiplicative under tensor
  products. To prove the second, we write a Pauli string on $2mB+1$ qubits, up
  to a phase, as
  $P=X^{a_1}Z^{b_1}\otimes\cdots\otimes X^{a_B}Z^{b_B}\otimes X^uZ^s$, where
  $a_j,b_j\in\mathbb F_2^{2m}$ and $u,s\in\mathbb F_2$. The term of
  $\ket*{\psi_{m,B}}$ labeled by $(z_1,\ldots,z_B)$ contributes to
  $\langle P\rangle=\langle\psi_{m,B}|P|\psi_{m,B}\rangle$ if and only if
  $z_j+a_j\in S$ for every $j$ and $u=\sum_j[f(z_j)+f(z_j+a_j)]$. Its
  contribution is then $(2m+2)^{-B}\prod_{j}(-1)^{b_j\cdot z_j+sf(z_j)}$. By
  Lemma~\ref{lem:shift}, the required value of $u$ is the same
  whenever $z_j+a_j\in S$ for every $j$.

  Now fix $s$ and all $a_j$ and $b_j$. If such $z_1,\ldots,z_B$ exist,
  then $\langle P\rangle=\prod_jC_s(a_j,b_j)$ for one value of $u$ and
  $\langle P\rangle=0$ for the other. If none exist, then $\langle
    P\rangle=0$ for both values of $u$, and $\prod_jC_s(a_j,b_j)=0$ because
  at least one factor is an empty sum. In either case, summing $|\langle
    P\rangle|^{2\alpha}$ over $u$ gives $\prod_j|C_s(a_j,b_j)|^{2\alpha}$.
  The sum over $s$, $a_j$, and $b_j$ is then
  $4^{mB}[A_0(\alpha)^B+A_1(\alpha)^B]$, and dividing by $2^{2mB+1}$ yields
  Eq.~\eqref{eq:moment}.
\end{proof}

\subsection{Sign of the entropy change}

By Lemma~\ref{lem:moments}, the entropy change
$M_\alpha(\phi_m^{\otimes B})-M_\alpha(\psi_{m,B})$ has the same sign as
$A_1(\alpha)-A_0(\alpha)$ for $\alpha>1$ and the opposite sign for
$0<\alpha<1$. At $\alpha=1$, where $A_1-A_0$ vanishes, it has the same
sign as the derivative of $A_1-A_0$.

\begin{lemma}
  \label{lem:difference}
  For every $\alpha>0$,
  \begin{multline}
    A_1(\alpha)-A_0(\alpha)\\
    =\frac{1}{4^{m}}\sum_{j=1}^{m+1}(-1)^{m-j}\binom{2m+2}{m+1-j}
    \left(\frac{j}{m+1}\right)^{2\alpha}.
    \label{eq:sign}
  \end{multline}
\end{lemma}

\begin{proof}
  Let $a\ne0$. By Lemma~\ref{lem:shift}, the sum in Eq.~\eqref{eq:Cs} either
  is empty or has exactly two terms, whose relative sign is $(-1)^{b\cdot
      a+s[f(z)+f(z+a)]}$. In the second case, the sign is $+1$ for half of the
  vectors $b$ and $-1$ for the other half, so $|C_s(a,b)|$ equals
  $1/(m+1)$ for one half and zero for the other. This holds for both values of
  $s$, so these terms cancel in $A_1-A_0$.

  Now let $a=0$. If $b$ has Hamming weight $k$, then
  $C_s(0,b)=[1+(2m-2k)+(-1)^{k+s}]/(2m+2)$, which equals
  $(m+1-k)/(m+1)$ if $k+s$ is even and $(m-k)/(m+1)$ if
  $k+s$ is odd. With $g(k)=|m+1-k|^{2\alpha}$, we obtain
  \begin{align}
     & 4^{m}(m+1)^{2\alpha}\,[A_1(\alpha)-A_0(\alpha)]\notag         \\
     & \quad=\sum_{k=0}^{2m}(-1)^k\binom{2m}{k}\,[g(k+1)-g(k)]\notag \\
     & \quad=-\sum_{k=0}^{2m+1}(-1)^k\binom{2m+1}{k}\,g(k)\notag     \\
     & \quad=-\frac12\sum_{k=0}^{2m+2}(-1)^k\binom{2m+2}{k}\,g(k).
    \label{eq:diffsum}
  \end{align}
  The last two equalities follow from Pascal's rule and, for the final one, the
  symmetry $g(2m+2-k)=g(k)$. In the last sum, the term with $k=m+1$ is zero,
  and the terms with $k=m+1-j$ and $k=m+1+j$ are equal. This gives
  Eq.~\eqref{eq:sign}.
\end{proof}

\begin{lemma}
  \label{lem:exponential}
  Let $0<\lambda_1<\cdots<\lambda_q$, and let $\mu_1,\ldots,\mu_q$ be
  nonzero real numbers. As a function of $\alpha$,
  $\sum_{j=1}^{q}\mu_j\lambda_j^{\alpha}$ has at most $q-1$ real zeros,
  counted with multiplicity.
\end{lemma}

\begin{proof}
  We use induction on $q$. The case $q=1$ is clear. For $q\ge2$, we
  multiply the function by $\lambda_1^{-\alpha}$, which does not change its
  zeros or their multiplicities. The derivative of the product is a function of
  the same form with $q-1$ terms, so it has at most $q-2$ real zeros by the
  induction hypothesis. The claim follows from Rolle's theorem.
\end{proof}

\begin{lemma}
  \label{lem:sign}
  For $\alpha>0$, the difference $A_1(\alpha)-A_0(\alpha)$ vanishes exactly
  at $\alpha=1,2,\ldots,m$, and these zeros are simple. The difference is
  positive for $m-1<\alpha<m$. If $m=2$, it is negative for
  $0<\alpha<1$.
\end{lemma}

\begin{proof}
  For $\alpha\in\{1,\ldots,m\}$, the last sum in Eq.~\eqref{eq:diffsum} is a
  finite difference of order $2m+2$ of the polynomial $(m+1-k)^{2\alpha}$ in
  $k$. Since its degree $2\alpha$ is less than $2m+2$, the sum is zero, and
  $A_1-A_0$ vanishes at these $m$ values of $\alpha$. By
  Eq.~\eqref{eq:sign} and Lemma~\ref{lem:exponential}, $A_1-A_0$ has at most
  $m$ zeros, counted with multiplicity, so it has no others and these zeros are
  simple.

  As $\alpha\to\infty$, $A_1-A_0$ tends to $-1/4^m$, the term with
  $j=m+1$ in Eq.~\eqref{eq:sign}. Hence it is negative for $\alpha>m$. Since
  it changes sign at each of its zeros, it is positive for $m-1<\alpha<m$ and,
  if $m=2$, negative for $0<\alpha<1$.
\end{proof}

\begin{proof}[Proof of Theorem~\ref{thm:counterexamples}]
  By Lemma~\ref{lem:protocol}, it is enough to compare the entropies of
  $\ket*{\psi_{m,B}}$ and $\ket{\phi_m}^{\otimes B}$ for a suitable
  $m$. Let $r_\alpha=A_1(\alpha)/A_0(\alpha)$. For $\alpha\ne1$,
  Lemma~\ref{lem:moments} gives
  \begin{equation}
    M_\alpha(\phi_m^{\otimes B})-M_\alpha(\psi_{m,B})
    =\frac{1}{\alpha-1}\log\frac{1+r_\alpha^{B}}{2}.
    \label{eq:amplification}
  \end{equation}

  \emph{Case 1: noninteger $\alpha>1$.} We choose
  $m=\lceil\alpha\rceil\ge2$, so that $m-1<\alpha<m$. Then $r_\alpha>1$ by
  Lemma~\ref{lem:sign}, and the entropy increases for every
  $B\ge1$. For large $B$, the increase is
  $B\log r_\alpha/(\alpha-1)+O(1)$. Since $n=2mB+1$, this equals
  $c_\alpha n+O(1)$ with $c_\alpha=\log r_\alpha/[2m(\alpha-1)]>0$.

  \emph{Case 2: $\alpha=1$.} We choose $m=2$. Since $\ket{\phi_2}$ is a
  pure state, we have $A_0(1)=P_1(\phi_2)=1$, and Lemma~\ref{lem:sign} gives
  $A_1(1)=1$. Hence $r_1=1$, and by Eq.~\eqref{eq:sign}, the derivative of
  $r_\alpha$ at $\alpha=1$ is
  $A_1'(1)-A_0'(1)=\frac{1}{24}\log\frac{256}{27}$. Taking the limit
  $\alpha\to1$ in Eq.~\eqref{eq:amplification}, we obtain
  \[
    M_1(\phi_2^{\otimes B})-M_1(\psi_{2,B})
    =\frac{B}{48}\log\frac{256}{27}>0.
  \]
  Since $n=4B+1$, we have $c_1=\log(256/27)/192$.

  \emph{Case 3: $0<\alpha<1$.} We again choose $m=2$. Then $r_\alpha<1$ by
  Lemma~\ref{lem:sign}, so both the logarithm in Eq.~\eqref{eq:amplification} and
  $\alpha-1$ are negative. Hence the entropy increases for every $B\ge1$,
  although by less than $\log2/(1-\alpha)$.
\end{proof}

\end{document}